\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amssymb,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage[letterpaper,margin=0.96in,headheight=14pt]{geometry}
\usepackage[hidelinks,bookmarks=false]{hyperref}
\hypersetup{pdfproducer={},pdfcreator={},pdftitle={},pdfauthor={},pdfsubject={},pdfkeywords={}}
\ifdefined\pdfinfoomitdate
\pdfinfoomitdate=1 \pdftrailerid{} \pdfsuppressptexinfo=-1
\fi
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\ebar}{\bar e}
\DeclareMathOperator{\defect}{def}
\title[Odd paths and graph embeddings]{Alavi--Erd\H{o}s et al.'s Graph Embedding Construction\\Fails for Every Odd Length Beyond Three}
\author{C. M. Hong}\address{Orchestration AI, Inc.}\date{30 December 2026. \quad DOI: \href{https://doi.org/10.5281/zenodo.25795710}{10.5281/zenodo.25795710}}
\begin{document}
\begin{abstract}
In 1988 Alavi, Boals, Chartrand, Oellermann and Erd\H{o}s proposed extending their graph embedding construction to every odd path length by inserting complete bipartite graphs between two layers. We show why this fails. For every regular input on $n\ge3$ vertices with an edge, and every odd $5\le k\le2n-1$, a path of length $k$ avoids both layers and has ends with identical neighborhoods. The linear bound for each fixed odd length survives. What does it cost to handle many lengths in a single host? Let $F_d^*(n)$ be the least order sufficient to embed every $n$-vertex graph as an induced subgraph of a connected graph in which every odd path of length at most $2d$ has ends of distinct degrees. We determine the exponential rate of these path-irregular graph embeddings. As $d\to\infty$ with $n\ge\lambda^d$, we have $F_d^*(n)=n(\lambda+o(1))^d$, where $\lambda=1.75487766\ldots$ is the square of the plastic number and satisfies $\lambda(\lambda-1)^2=1$. For each fixed $0<\varepsilon<1$, the cost is subquadratic below $(1-\varepsilon)\log_\lambda n$ and quadratic above $(1+\varepsilon)\log_\lambda n$. Imposing all odd lengths simultaneously costs $\Theta(n^2)$ in the worst case.
\end{abstract}
\maketitle

\section{Introduction}

Graphs are finite and simple. A path has distinct vertices, may have chords and has length equal to its number of edges. A connected graph $H$ is \emph{$k$-path irregular} if every path of length $k$ has ends of different degrees in $H$. The length in this definition need not be the distance between the ends.

For a set $S$ of positive integers, let $F_S(n)$ be the least $N$ such that every graph $G$ of order $n$ is an induced subgraph of some connected graph $H$ of order at most $N$ that is $k$-path irregular for every $k\in S$. We call $H$ a \emph{host}. It may depend on $G$. Write $F(n)$ when $S$ consists of all positive odd integers, and
\[
F^*_d(n)=F_{\{1,3,\dots,2d-1\}}(n).
\]

Alavi, Boals, Chartrand, Oellermann and Erd\H{o}s \cite{ABC} studied path irregularity and stated that a host of linear order exists for each fixed odd length. We ask what it costs to handle many odd lengths with one host. The two extremes have different orders.

\begin{theorem}\label{main}
For $n\ge3$, put $a=\lfloor(n-1)/2\rfloor$. Then
\[
a(a+1)\ \le\ F(n)\ \le\ \frac{13(n+1)^2+3(n+1)}2 .
\]
In particular $F(n)=\Theta(n^2)$. For every fixed finite set $S$ of positive odd integers, $F_S(n)=\Theta_S(n)$.
\end{theorem}

Our main result describes the passage from linear to quadratic order. Let $\lambda=1.75487\ldots$ be the real number greater than one with $\lambda(\lambda-1)^2=1$. Taking square roots shows that $x=\sqrt\lambda$ satisfies $x^3=x+1$, so $\lambda$ is the square of the plastic number. Theorem~\ref{rate} states that
\[
F^*_d(n)\le 32\lambda^d(n+1)+3,\qquad F^*_d(n)\ge c_\rho\min\{n^2,\,n\rho^d\}\quad(1<\rho<\lambda),
\]
where $c_\rho>0$ depends only on $\rho$. In particular, $(F^*_d(n)/n)^{1/d}\to\lambda$ as $d\to\infty$ with $n\ge\lambda^d$. For fixed $0<\varepsilon<1$ the order is $o(n^2)$ when $d\le(1-\varepsilon)\log_\lambda n$ and $\Theta_\varepsilon(n^2)$ when $d\ge(1+\varepsilon)\log_\lambda n$.

The proof of \cite[Proposition~3]{ABC} gives the starting point for our lower bounds. When all odd lengths are imposed, the vertices of a nonbipartite block have distinct degrees in the host. Section 3 turns distinct degrees into a count of vertices outside the block. For a bounded range of lengths we grow a set in layers, each consisting of the vertices with at least two neighbors in the set so far. Short paths of both parities keep the degrees distinct, and distinct degrees force the layers to grow. Section 7 derives an explicit exponential bound from this. Section 9 finds the exact base. It shows that on an interval of slow growth, every connected piece that crosses the interval is bipartite after a negligible number of edge deletions.

The bounded-range upper bounds build a host level by level so that vertices of equal degree lie far from the only level that has internal edges. Section 5 gives the simplest version, and Section 8 the one with base $\lambda$.

\subsection*{The 1988 construction}
For odd lengths beyond three, \cite[p.~209]{ABC} proposes a modification of the length-three construction in one sentence. We show in Section 4 that this modification fails for every regular input of order $n\ge3$ with at least one edge and every odd $k$ with $5\le k\le 2n-1$. The linear bound for a fixed odd length is still correct. Theorem 4 proves it. Wang and Yue \cite[p.~1]{WY} cite the bound as known.

\subsection*{Related work}
The even-length question in \cite[Problem 3]{ABC} has recently been answered by Wang and Yue \cite{WY} and by OpenAI Codex and Davis \cite{D}. The construction in \cite[\S3]{D} handles length $2t$ and every odd length up to $3t-2$ simultaneously, for $t\ge2$. This already gives existence for every bounded set of odd lengths. The explicit bound on the order in \cite[\S6]{D}, for length $2t$ and all shorter odd lengths, is $N^{O_t(N)}$ with $N=n+1$.

\subsection*{Formal verification}
We verify Theorem~\ref{rate} end to end in Lean~4, including the lower bound for arbitrary hosts and the limit. Section~10 explains how the formal proof replaces the asymptotic choice of a slowly growing interval by a finite estimate on every sufficiently late interval of a fixed length.

\section{An upper bound for all odd lengths}

\begin{proof}[Proof of the quadratic upper bound]
Adjoin a universal vertex to $G$. Denote the resulting connected graph by $B$, put $m=n+1$, and number its vertices $v_0,\ldots,v_{m-1}$ in any order. For each $i$ take a separate complete bipartite graph with parts $A_i,C_i$ of sizes
\[
        \alpha_i=2m+1+i,\qquad \gamma_i=3m+1+2i.
\]
Join $v_i$ to exactly $t_i=m+1+i-d_B(v_i)$ vertices of $A_i$. These are the only additional edges. Since $d_B(v_i)\le m-1$, we have $1\le t_i\le 2m<\alpha_i$. Thus the host is connected and contains $G$ as an induced subgraph.

The degrees in the host are
\[
\begin{array}{c|c}
  \text{vertices}&\text{degrees}\\ \hline
  v_i&m+1+i\\
  C_i&2m+1+i\\
  A_i&3m+1+2i\ \text{or}\ 3m+2+2i
\end{array}
\]
The three ranges are disjoint, and within any row the sets of values for distinct indices are disjoint. Consequently two distinct vertices of equal degree belong to the same part of the same bipartite graph.

A simple path between them cannot leave $A_i\cup C_i\cup\{v_i\}$, since it would have to use $v_i$ twice. This subgraph is bipartite with parts $A_i$ and $C_i\cup\{v_i\}$. Every such path therefore has even length. The exact order is
\[
  m+\sum_{i=0}^{m-1}(5m+2+3i)=\frac{13m^2+3m}{2}.\qedhere
\]
\end{proof}

\section{How distinct degrees force extra vertices}

For subsets $P,Q$ of a graph $H$ let $e(P,Q)$ count ordered pairs in $P\times Q$ that are adjacent. Put $\bar e(P,P)=|P|^2-e(P,P)$, so every diagonal pair counts as a nonedge. Write $D(P)=\sum_{x\in P}d_H(x)$.

\begin{lemma}\label{gap}
Let $B\subseteq V(H)$ have distinct degrees in $H$, and suppose every vertex outside $B$ has at most one neighbor in $B$. Put $p=\lceil |B|/2\rceil$ and $q=\lfloor |B|/2\rfloor$. There is a partition $B=P\sqcup Q$ with $|P|=p$, $|Q|=q$ and
\begin{equation}\label{balance}
       |V(H)|\ge q+\bar e(P,P)+e(Q,Q).
\end{equation}
\end{lemma}
\begin{proof}
Take the $p$ highest degrees for $P$ and the rest for $Q$. List all degrees on $B$ as $d_1<\cdots<d_{p+q}$. For $1\le i\le q$, we have $d_{p+i}-d_i\ge p$. The middle term, when present, contributes a nonnegative amount to the top sum. Thus $D(P)-D(Q)\ge pq$.

Write $U=V(H)\setminus B$. The edges between $P$ and $Q$ cancel, so
\[
 pq\le D(P)-D(Q)
 =p^2-\bar e(P,P)-e(Q,Q)+e(P,U)-e(Q,U).
\]
Now $e(P,U)\le |U|$ and $p^2-pq\le p$. Adding $q$ gives~\eqref{balance}.
\end{proof}

The two counts in~\eqref{balance} measure how far this partition is from a clique and an independent set. In the terminology of Hammer and Simeone~\cite{HS}, their sum is $p$ plus twice the number of edge edits needed for this particular split partition. Here the partition is fixed. Section~7 minimizes the ordered count over all partitions.

\begin{proof}[Proof of the quadratic lower bound]
Consider a copy of $K_{a,a}$ with parts $A,C$, together with a vertex $w$ adjacent to all its vertices. If $n=2a+2$, add one more vertex to the part containing $w$, giving $K_{a,a,2}$ instead of $K_{a,a,1}$. Let $H$ be any admissible host. The copy is induced, so $A$ and $C$ are still independent in $H$.

Choose $u\in A$ and $v\in C$. Starting with the triangle $wuv$, take a maximal vertex set $B$ containing it such that any two distinct vertices of $B$ are joined within $B$ by paths of both parities. The triangle itself has this property. If a vertex $z$ outside $B$ had two neighbors in $B$, then for each $y\in B$ we could choose a neighbor of $z$ in $B$ different from $y$ and prepend one edge to paths of both parities from that neighbor to $y$. Paths between old pairs stay inside $B$, contradicting maximality.

In particular $A\cup C\subseteq B$, since each vertex of $A$ sees $w,v$ and each vertex of $C$ sees $w,u$. All degrees on $B$ are distinct because every pair is joined by an odd path. This is the parity argument of \cite[Proposition~3]{ABC}, here given directly so that no block decomposition is needed.

Use Lemma~\ref{gap} and set $x=|A\cap P|$, $y=|C\cap P|$. The two independent sets contribute at least $x^2+y^2$ ordered nonedges in $P$. The complete bipartite graph between their remaining vertices contributes at least $2(a-x)(a-y)$ ordered edges in $Q$. Since $q\ge a$, we obtain
\[
 |V(H)|\ge a+x^2+y^2+2(a-x)(a-y)
                      =a+a^2+(x+y-a)^2\ge a(a+1).\qedhere
\]
\end{proof}

\section{The proposed extension in the 1988 paper}

Proposition~5 of \cite[pp.~207--209]{ABC} starts with an $r$-regular graph on $x_1,\ldots,x_n$ and introduces sets $T,U,V,W$. In the part of the construction we need,
\[
 |T|=n-1,\quad |U|=n+r-1,\quad |V|=2n,\qquad
 x_i t_j\in E(H)\ \Longleftrightarrow\ j<i .
\]
All $u\in U$ have neighborhood $T\cup V$ and degree $3n-1$. In particular none sees $W$. On p.~209, immediately before Corollary~1, the authors propose “adding additional copies of the graph $K_{2n,2n}$ between $V$ and $W$ in the graph $H$” and say that “we may modify this proof” for odd $k\ge3$. They give no further instructions. We test the insertion alone, allowing even the edges between $V$ and $W$ to be replaced. In particular, no new neighbor is added to $U$.

\begin{proposition}\label{fail}
For every regular input of order $n\ge3$ with at least one edge, every modification confined to the interface between $V$ and $W$ leaves paths with equal-degree ends of every odd length $5\le k\le 2n-1$.
\end{proposition}
\begin{proof}
Some edge $x_ix_j$ avoids $x_1$. Otherwise all other vertices would have only $x_1$ as a neighbor, forcing degree one there and degree $n-1$ at $x_1$, contrary to regularity. Order the edge so that $2\le i<j$. Then
\[
                 u_1,t_1,x_i,x_j,t_2,u_2
\]
is a five-edge path. For $k=5+2s$, insert the successive pairs
$(t_3,u_3),\ldots,(t_{s+2},u_{s+2})$ immediately after $u_1$, using no pairs when $s=0$. All these steps exist because $U$ and $T$ are completely joined. Since $s\le n-3$, we have $s+2\le n-1=|T|\le |U|$. The vertices are distinct. Both ends retain their common neighborhood, and no path edge meets $V$ or $W$.
\end{proof}

For $K_3$ the path is $u_1,t_1,x_2,x_3,t_2,u_2$, with both ends of degree eight. Proposition~\ref{fail} leaves the original length-three construction and the embedding conclusion intact.

\section{Linear order for a bounded range}

\begin{theorem}\label{finite}
For every integer $d\ge1$, every graph of order $n$ embeds as an induced subgraph of a connected graph of order at most
\[
                      4\cdot3^d(n+1)+3
\]
that is $k$-path irregular for every odd $k\le 2d$.
\end{theorem}

\begin{proof}
Add a universal vertex and call the resulting graph level zero. We construct $d$ further levels. At stage $j$, all vertices below level $j$ have pairwise distinct degrees and will receive no more edges. There is no restriction yet on degrees at level $j$.

Let $M$ be the current order. Give the current vertices distinct indices from $0$ to $M-1$. For each vertex $x$ at level $j$ with index $i(x)$, set
\[
                   f(x)=M+1+i(x)-\deg(x).
\]
Form level $j+1$ from $\max_x f(x)$ independent vertices in a fixed order, joining $x$ to the first $f(x)$ of them. Here the maximum is over level $j$. Every $f(x)$ lies between $1$ and $2M$, and a maximizing vertex sees the whole new level. The new degrees on level $j$ are distinct and exceed $M$, whereas every earlier degree is at most $M-1$. This proves the invariant and preserves connectedness. The order at most triples at each step.

After $d$ steps let the order be $M$ and put $D=M+1$. Add two independent levels of sizes $D$ and $2D$. Join consecutive levels completely from level $d$ onwards. The resulting degrees satisfy
\[
\begin{array}{c|c}
 \text{level}&\text{degree}\\ \hline
 <d & <D\ \text{and pairwise distinct}\\
 d & \text{strictly between }D\text{ and }2D\\
 d+1 & \text{at least }2D\\
 d+2 & D
\end{array}
\]
The strict lower inequality on level $d$ uses the fact that every vertex there already had a neighbor. Thus different vertices of equal degree lie at the same level $h\ge d$.

Every edge outside the initial graph changes the level by one. An odd path with both ends at level $h$ must therefore use an edge internal to level zero. It needs at least $h$ edges to descend, one there and $h$ to return. Its length is at least $2h+1>2d$. Finally, the order is $M+3D=4M+3$, with $M\le3^d(n+1)$.
\end{proof}

For a nonempty finite set $S$ of positive odd lengths take $d=(\max S+1)/2$. For $S=\varnothing$ take $d=1$. Together with the trivial lower bound $n$ this completes Theorem~\ref{main}.

\section{The cost of a growing range}
The previous construction gives a coefficient exponential in $d$. The next result forces at least linear growth until the quadratic scale. This bound is useful for small $d$ and supplies the cut estimate for Section~7.

\begin{theorem}\label{cost}
For $n\ge3$, $d\ge2$ and $a=\lfloor(n-1)/2\rfloor$,
\[
 F_d^*(n)\ge\min\left\{\frac{a^2}{2},\frac{2(d+1)a}{3}\right\}
 \quad\text{and}\quad F_d^*(n)\ge\min\left\{\frac{n^2}{32},\frac{nd}{6}\right\}.
\]
\end{theorem}
\begin{proof}
Use the same tripartite input as in Section~3 and let $N$ be the order of any admissible host. Start with $B_0=A\cup C\cup\{w\}$, omitting the extra vertex when $n$ is even. Form $B_{j+1}$ by adjoining simultaneously all outside vertices with at least two neighbors in $B_j$. Put $B_{-1}=\varnothing$, $L_j=B_j\setminus B_{j-1}$ and $\ell_j=|L_j|$.

Every distinct pair in $B_j$ has paths of both parities inside $B_j$ of length at most $3+2j$. At level zero an adjacent pair lies in a triangle. Two vertices in the same part have a two-edge path through $w$ and a three-edge path using $w$ and a vertex in the opposite part. For one new endpoint choose an old neighbor distinct from the other endpoint. For two new endpoints choose distinct old neighbors, possible since each has at least two choices. Extend the old paths by one or two edges. These paths remain simple because the new endpoints lie outside the old set. In particular all host degrees on $B_j$ are distinct for $0\le j\le d-2$.

Fix such a $j$. Apply the degree ordering of Lemma~\ref{gap} to $B_j$ with $U=V(H)\setminus B_j$. Every vertex of $U$ has at most one neighbor in $B_{j-1}$, and those outside $B_{j+1}$ have at most one in $B_j$. Thus
\[
 e(P,U)\le e(B_j,U)\le |U|+\ell_j\ell_{j+1}.
\]
Indeed, all edges beyond the allowance of one per outside vertex can be charged to $L_j\times L_{j+1}$. Repeating the degree-sum calculation with this allowance, and using the same two independent sets as in Section~3, gives
\[
 a^2+a\le q+\bar e(P,P)+e(Q,Q)\le N+\ell_j\ell_{j+1}.
\]
If $2N\ge a^2$ we are done with the first bound. Otherwise $\ell_j\ell_{j+1}>a^2/2$, so $\ell_j+\ell_{j+1}\ge 4a/3$. Summing for $1\le j\le d-2$ counts each layer after $L_0$ at most twice. This sum is empty for $d=2$. Hence
\[
 N\ge 2a+1+\frac{2a(d-2)}3\ge\frac{2(d+1)a}{3}.
\]
The second bound follows from $n\le4a$, since $\lfloor(n-1)/2\rfloor\ge n/4$ for $n\ge3$.
\end{proof}

\section{Exponential growth and the quadratic threshold}

Let $r=1.46557\ldots$ be the real root of $r^3=r^2+1$.

\begin{theorem}\label{exp}
For $n\ge3$, $d\ge1$ and $a=\lfloor(n-1)/2\rfloor$,
\[
F^*_d(n)\ \ge\ \min\left\{\frac{a^2}{16},\ a\,r^{\,d-5}\right\}.
\]
In particular,
\[
\tfrac1{256}\min\{n^2,\,r^dn\}\ \le\ F^*_d(n)\ \le\ 13\min\{n^2,\,3^dn\}.
\]
\end{theorem}

The first $d$ at which $F^*_d(n)\ge n^2/256$ is therefore of order $\log n$. Explicitly,
\[
n\le r^d\ \Longrightarrow\ n^2\le256\,F^*_d(n)\ \Longrightarrow\ n\le3328\cdot3^d .
\]

We first collect three estimates for arbitrary hosts. Section 9 uses them again.

\subsection*{Defect}
We use the ordered edge counts of Section 3. The \emph{defect} of a set $S\subseteq V(H)$ is
\[
\defect(S)=\min_{P\sqcup Q=S}\bigl(\ebar(P,P)+e(Q,Q)\bigr),
\]
where the parts may have any sizes. Restricting a partition shows that defect is monotone under inclusion. The count in Section 3 gives $\defect(A\cup C\cup\{w\})\ge a^2$. If the host degrees on $S$ are distinct, then
\begin{equation}\label{outside}
\defect(S)\le|S|+e(S,V(H)\setminus S).
\end{equation}
To see this, split $S$ into its $p=\lceil|S|/2\rceil$ highest degrees $P$ and the remaining $q$ vertices $Q$. As in Lemma 2, $pq\le p^2-\ebar(P,P)-e(Q,Q)+e(P,V(H)\setminus S)$, and $p^2-pq\le p\le|S|$.

\subsection*{A vertex of high degree and small charge}
Let $S$ have distinct host degrees, let $t$ be a positive integer with $|S|\ge t$, and let $f$ be a nonnegative charge on $S$ with total less than $t^2$. Then some $v\in S$ satisfies
\begin{equation}\label{cheap}
\deg_Hv\ge|S|-t,\qquad f(v)<t .
\end{equation}
Indeed, at most $|S|-t$ distinct nonnegative integers lie below $|S|-t$. At least $t$ vertices of $S$ therefore have degree at least $|S|-t$, and they cannot all have charge at least $t$. In particular, if $|S|\ge cm$ for fixed $c>0$ and the total charge is $o(m^2)$, we can take $t=o(m)$ by rounding the square root of the charge up and adding one.

\subsection*{Growth of the layers}
Expand an arbitrary nonempty set $B_0$ as in Section 6, and write $b_j=|B_j|$. A vertex outside $B_{i+1}$ has at most one neighbor in $B_i$. Hence
\[
e(B_i,V(H)\setminus B_{i+1})\le N\qquad(i\ge0),
\]
and at most $N$ edges of $H$ skip a layer. If the degrees on $B_j$ are distinct, then
\begin{equation}\label{cut2}
\defect(B_0)\le\defect(B_j)\le N+\ell_j\ell_{j+1}.
\end{equation}
This follows from \eqref{outside} and the estimate $e(B_j,U)\le|U|+\ell_j\ell_{j+1}$ of Section 6 with $U=V(H)\setminus B_j$.

Now let $j\ge4$, let the degrees on $B_j$ be distinct, and let $t$ be an integer with
\[
3N<t^2,\qquad 2t+1\le\min\{b_0,\ b_j-b_2\}.
\]
We claim that
\begin{equation}\label{slow}
\ell_{j+1}\ge b_{j-2}-2t .
\end{equation}
Charge each vertex of $B_j$ for its neighbors outside $B_{j+1}$, each vertex of $B_{j-1}$ also for its neighbors outside $B_j$, and each vertex of $B_1$ also for its neighbors outside $B_2$. The total is at most $3N<t^2$. Let $v$ be the vertex given by \eqref{cheap} for $S=B_j$, so $\deg_Hv\ge b_j-t$. There are three cases.
\begin{itemize}
\item If $v\in B_1$, then fewer than $t$ of its neighbors lie outside $B_2$, so $\deg_Hv<b_2+t\le b_j-t$, a contradiction.
\item If $v\in B_{j-1}\setminus B_1$, then $v$ has at most one neighbor in $B_0$ and fewer than $t$ outside $B_j$. Hence $\deg_Hv\le b_j-b_0+t<b_j-t$, a contradiction.
\item Otherwise $v\in L_j$. It has at most one neighbor in $B_{j-2}$, fewer than $t$ outside $B_{j+1}$, and $v$ is not its own neighbor. Hence $\deg_Hv\le(b_j-b_{j-2})+\ell_{j+1}+t$, and \eqref{slow} follows.
\end{itemize}

\begin{proof}[Proof of Theorem~\ref{exp}]
Use the input and the seed $B_0=A\cup C\cup\{w\}$ of Theorem 5, and let $N$ be the order of an admissible host. If $d\le4$, then $N\ge2a+1>a\,r^{d-5}$. Let $d\ge5$ and suppose $16N<a^2$. By the proof of Theorem 5, the degrees on $B_j$ are distinct and $\ell_j\ell_{j+1}\ge a^2+a-N$ for $0\le j\le d-2$.

Since $16(2a+1)\le16N<a^2$, we have $a>32$. Put $t=\lfloor a/2\rfloor$. Then $t^2\ge(a-1)^2/4>3a^2/16>3N$ and $2t+1\le a+1\le b_0$. The cut at $j=3$ gives $\ell_3\ell_4>15a^2/16$, so
\[
b_4-b_2=\ell_3+\ell_4\ge2\sqrt{\ell_3\ell_4}>a+1 .
\]
The hypotheses of \eqref{slow} therefore hold for $4\le j\le d-2$, and $2t\le a$. Put $c_i=b_i-a$. Then
\[
c_{j+1}\ge c_j+c_{j-2}\qquad(4\le j\le d-2).
\]
We prove $c_i\ge a\,r^{i-4}$ for $2\le i\le d-1$. For $i\le4$ this holds because $c_i\ge b_0-a=a+1$. For $j\ge4$, induction gives
\[
c_{j+1}\ge a\,(r^{j-4}+r^{j-6})=a\,r^{j-6}(r^2+1)=a\,r^{j-3}.
\]
At $i=d-1$ this yields $N\ge b_{d-1}\ge a+a\,r^{d-5}$, which proves the first bound.

For the uniform bounds, recall $n\le4a$. Then $a^2/16\ge n^2/256$, and $a\,r^{d-5}\ge r^dn/(4r^5)\ge r^dn/28$. For the upper bounds use Theorem 1 with $\tfrac12\bigl(13(n+1)^2+3(n+1)\bigr)\le13n^2$, and Theorem 4 with $4\cdot3^d(n+1)+3\le6\cdot3^dn$, both for $n\ge3$. \end{proof}

\medskip
For $2\le d\le10$, Theorem~\ref{cost} gives a stronger lower bound since $r^{d-5}<2(d+1)/3$ throughout this range. The base $r$ falls short of $\lambda$ because \eqref{slow} allows edges within layers. The next two sections remove this loss.

\section{The exponential rate}

Let $\lambda$ be the unique real number greater than one satisfying
\[
                \lambda(\lambda-1)^2=1
       \qquad (\lambda=1.75487766\ldots).
\]
This is the square of the plastic number. Existence and uniqueness follow by strict increase on $[1,\infty)$, with $3/2<\lambda<2$.
The following result identifies the rate in the exponent. It leaves open the loss in the multiplicative constant as the lower base approaches $\lambda$.

\begin{theorem}\label{rate}
For $n\ge3$ and $d\ge1$,
\[
 F_d^*(n)\le 32\lambda^d(n+1)+3 .
\]
For each $1<\rho<\lambda$ there is a constant $c_\rho>0$, independent of $d,n$, such that
\[
             F_d^*(n)\ge c_\rho\min\{n^2,n\rho^d\}.
\]
In particular, if $d\to\infty$ and $n\ge\lambda^d$, then
$\big(F_d^*(n)/n\big)^{1/d}\to\lambda$.
\end{theorem}

Consequently, for each fixed $0<\varepsilon<1$ the order is $o(n^2)$ if $d\le(1-\varepsilon)\log_\lambda n$, and $\Theta_\varepsilon(n^2)$ if $d\ge(1+\varepsilon)\log_\lambda n$, as $n\to\infty$. For the second assertion choose $\rho=\lambda^{1/(1+\varepsilon)}$ and use Theorem~\ref{main} for the upper bound.

\subsection*{The upper bound}
We refine the construction in Section~5. Denote the size of the current level by $x$, that of the preceding level by $y$, and the total size of all still earlier levels plus $n+1$ by $z$. Initially $(x,y,z)=(n+1,0,n+1)$. Number the current vertices $0,\ldots,x-1$ so that their current degrees $h_i$ satisfy
\[
           h_i\le z+y,\qquad i+1+y\le x+h_i .
\]
These inequalities hold initially in any order. The degrees on earlier levels are distinct and at most $z+y$. Give vertex $i$ its first $f_i=z+y+1+i-h_i$ neighbors in a new level of size $b=\max_i f_i$. Its degree becomes $z+y+1+i$, so the distinctness and upper bound persist for the new triple
\[
 (x',y',z')=(b,x,z+y),\qquad i+1\le f_i\le x+z.
\]
The new vertex in position $k$, counting from zero, has at most $x$ neighbors and at least $x-k$, since every row $i\ge k$ reaches it. Number it $b-1-k$ for the next round. This proves both degree inequalities. A maximizing row connects the entire new level.

Put $W(x,y,z)=\lambda(\lambda-1)x+y+\lambda z$. The identity for $\lambda$ gives
\[
 W(x+z,x,z+y)=\lambda W(x,y,z).
\]
The order is at most $x+y+z\le2W$, and $W$ starts at $\lambda^2(n+1)$. After $d$ steps the order is at most $8\lambda^d(n+1)$. The same two final levels as in Section~5 multiply this by four and add three, proving the upper bound.

This rate is sharp for this particular method. Consider a connected graph with levels $0,\ldots,d$ whose edges are internal to level zero or join consecutive levels, and whose degrees below level $d$ are all distinct. Assume level zero is nonempty and level $d$ is attained. At level $j<d$ use $x,y,z$ as above, now with no additive offset in $z$. Some vertex in the first $x+y+z$ vertices has degree at least $x+y+z$, by positivity and distinctness. It lies on level $j$ since earlier vertices have no neighbors outside the prefix. For $j>0$ it has at most $y+b$ neighbors, where $b$ is the next level size, so $b\ge x+z$. At $j=0$ this last assertion need not hold. Start the comparison instead at $j=1$, where $W$ is at least the initial level size. Thus the same weight grows by at least $\lambda$ per further step.

\section{Why arbitrary hosts have the same exponential rate}
\label{universal}

The idea is to look at a fixed number of consecutive steps on which growth is slow. After discarding a negligible number of edges, every connected piece crossing this interval must be bipartite. Otherwise it would give a better starting set for the expansion. In the bipartite pieces we can shift some vertices one level forward and recover the recurrence of Section~8.

\begin{lemma}\label{pieces}
Fix $K\ge1$. Suppose $m\to\infty$, $R\to\infty$, and $\Delta=o(m^2)$. Consider graphs on at most $Km$ vertices with integer levels, each edge changing level by at most one. Suppose these graphs are subgraphs of hosts in which at most $o(m^2)$ edges between the displayed vertices skip a level. Suppose also that every set in the host with paths of both parities of length at most $R$ inside the set between every two distinct members has defect at most $\Delta$. Then we may discard $o(m^2)$ edges so that every remaining connected component meeting levels at least six apart is bipartite.
\end{lemma}
\begin{proof}
Fix an integer $k\ge2$ and $0<\delta<1$. In this cut argument $e(A,B)$ counts edges of the displayed graph, before any cuts, and the defect is always computed in the host. Split any piece $S$ admitting a nontrivial partition $A,B$ with $k e(A,B)\le |A||B|$, deleting all edges across that cut. The total number deleted is at most $K^2m^2/(2k)$ since each pair is separated only once. Delete the internal edges of final pieces of order at most $\delta m$, at cost at most $K\delta m^2/2$.

A remaining piece of order $s>\delta m$ has minimum degree at least $s/k$ by singleton cuts. Put $h=2k^2$. For large $m$ the diameter is at most $h$ even after deleting any $2h+2$ or fewer vertices. Indeed if a surviving vertex $b$ is beyond distance $h$ from $a$, each surviving ball $A$ about $a$ of radius less than $h$ misses all original neighbors of $b$. Hence its complement in the original piece has size at least $s/k$. By the cut inequality, more than $s/k^2$ vertices outside $A$ originally had neighbors in $A$. At most $2h+2$ were deleted, so the ball gains at least $s/(2k^2)$ vertices at each step, impossible.

Suppose the piece is nonbipartite. For distinct $a,b$ color the vertices other than $a$ by parity of distance to $b$ after removing $a$. If this is a proper coloring, $a$ has neighbors of both colors, giving the required two paths. Otherwise an edge $vw$ joins vertices at equal distance. From $v$ take a shortest path to $b$ and the edge to $w$ followed by a shortest path from $w$ to $b$. The latter path avoids revisiting $v$ by equality of distances. Join $a$ to $v$ avoiding the other vertices of both paths, at most $2h+2$ forbidden vertices. Concatenation gives two simple paths of opposite parities of lengths at most $2h+1$. Eventually $R\ge2h+1$, so the piece has defect at most $\Delta$.

If it spans six levels of difference, take the two balls of radius two in the piece about vertices at the extreme levels. Each ball contains at least $(\delta m/k)^2$ ordered edges, by counting edges from neighbors of its center. All pairs across the balls differ by at least two levels. In a split of defect $o(m^2)$, the independent side contains only $o(m^2)$ ordered edges. Hence each ball has $\Omega_{K,k,\delta}(m)$ vertices on the clique side, as any vertex accounts for at most $2Km$ ordered edges. Between these two groups almost all pairs are missing in the host, contradicting the defect bound. Thus no such piece is nonbipartite. Since the minimum discarded fraction relative to $m^2$ has limsup at most $K^2/(2k)+K\delta/2$ for every fixed $k,\delta$, it tends to zero.
\end{proof}

\begin{proof}[Proof of the lower bound in Theorem~\ref{rate}]
Suppose the bound fails for some $1<\rho<\lambda$. Take a sequence of the tripartite inputs of Section~3 with admissible hosts of orders
\[
               N=o(n^2),\qquad N=o(n\rho^d).
\]
Indeed, the minimum budget works for each such input. Since $N\ge n$, both $n$ and $d$ tend to infinity. Put $R=\lfloor\sqrt d\rfloor$. Choose a set $B_0$ of maximum defect $\Delta$ among sets satisfying the two-parity condition of Lemma~\ref{pieces} with bound $R$. The original tripartite seed qualifies eventually. Thus $\Delta\ge a^2$, $N=o(\Delta)$ and $b_0\ge\sqrt \Delta$ by the all-clique split.

Expand from this new seed as in Section~6. The same path argument gives both parities within length $R+2j$, so degrees are distinct on $B_j$ for $j\le d-R$. By \eqref{cut2}, consecutive layer sizes have product at least $\Delta-N$, so $b_j/\sqrt \Delta\to\infty$ whenever $j\to\infty$ in that range. Moreover \eqref{slow} applies for $4\le j\le d-R$ with $t=\lfloor\sqrt{3N}\rfloor+1=o(\sqrt \Delta)$, since $b_j-b_2\ge\ell_3+\ell_4$.

Choose $\rho<\sigma<\lambda$ and fix $L\ge16$ so large that
\[
             \lambda^{L-9}/200>\sigma^L .
\]
Consider consecutive blocks of $L$ steps starting at $R$, with final index at most $d-R$. If every block increased by a factor greater than $\sigma^L$, we would have $N\ge b_R\sigma^{d-2R-L}$, impossible since $b_R\ge a$ and $R=o(d)$. Fix a block $[j,T]$ with $T=j+L$ and $b_T\le\sigma^L b_j$. Since $T\le d-R$, the host degrees on $B_T$ are distinct, so \eqref{outside} and \eqref{cheap} apply to its subsets whenever the charge condition holds.

Write $m=b_j$, so $\Delta=o(m^2)$ and $N=o(m^2)$. In $B_T$ remove all edges skipping a layer, at most $N$, and apply Lemma~\ref{pieces} with $K=\sigma^L$. Write $J$ for the remaining graph. Call a component crossing if it meets both $B_{j+6}$ and $L_T$. The union $C$ of crossing components is bipartite.

\smallskip\noindent\textbf{A fixed fraction crosses.}
We claim $|C\cap B_{j+6}|\ge m/100$ eventually. Otherwise pass to a subsequence where this fails. Let $S$ consist of all components of $J$ not meeting $L_T$. Only $o(m^2)$ host edges leave $S$, since it lies in $B_{T-1}$ and the edges to the outside of $B_T$ number at most $N$. Thus $\defect(S)=o(m^2)$ by \eqref{outside}. Fix a minimizing split $P,Q$ of $S$.

Both $B_j\cap S$ and $L_{j+4}\cap S$ have size at least $0.9m$ eventually. This follows from the assumed failure and $\ell_{j+4}\ge b_{j+1}-2t\ge m-o(m)$ by \eqref{slow}. In each of these two sets at least $0.3m$ vertices have host degree at least $m/2$, by distinctness. The first set has its $J$-neighbors in $B_{j+1}$, the second in $B_{j+5}\setminus B_{j+2}$. Each of these two respective regions contains at least $m/10$ members of $P$. Indeed, otherwise at least $0.2m$ of the high-degree vertices in the corresponding set are in $Q$. Together they have at least $0.2m\cdot(0.5m-0.1m)-o(m^2)$ ordered edges to $Q$, since all their $J$-neighbors lie in $S$ and only $o(m^2)$ incidences are lost. This contradicts $e(Q,Q)=o(m^2)$. But the two regions are separated by at least two levels, contradicting $\bar e(P,P)=o(m^2)$. This proves the claim.

\smallskip\noindent\textbf{Recovering the sharp recurrence.}
Give $C$ a proper two-coloring with colors zero and one. Move each vertex from its original layer $i$ to the unique index in $\{i,i+1\}$ of parity equal to its color. On each edge of $J[C]$ the new indices differ by an odd number at most two, hence exactly one. Denote the new level sizes by $x_i$ and their prefix sums by $s_i$. We have $s_{j+7}\ge m/100$. Through index $T-1$ the sum of all degrees lost on passing from the host to $J[C]$ is $o(m^2)$, counting only vertices of $C$ in these indices. Indeed, none is in $L_T$ and no retained edge goes to a different component.

By \eqref{cheap} some vertex in the prefix through $j+7$ has retained degree at least $m/100-o(m)$. Its neighbors give $m/100-o(m)$ vertices of one color through $j+8$. Apply \eqref{cheap} to this set of neighbors. Its selected vertex has at least $m/100-o(m)$ neighbors of the opposite color through $j+9$. Thus both colors occur at least $m/200$ times through $j+9$.

For $j+9\le i<T$ choose a vertex of retained degree at least $s_i-o(m)$ in the prefix through $i$ by \eqref{cheap}. It must be on level $i$, since any earlier vertex has all retained neighbors in that prefix and misses its own color. Therefore
\[
    x_{i-1}+x_{i+1}\ge s_i-o(m),\qquad
    x_{i+1}\ge x_i+s_{i-2}-o(m).
\]
For $W_i=W(x_i,x_{i-1},s_{i-2})$ this gives $W_{i+1}\ge\lambda W_i-o(m)$. At the start $W_{j+9}\ge m/100$ since $s_{j+7}\ge m/100$. Finally $W_T\le2b_T$, and $L$ is fixed. Hence
\[
       b_T\ge \lambda^{L-9}m/200-o(m)>\sigma^L m,
\]
a contradiction. Taking $d$th roots in the two bounds, then letting $\rho$ increase to $\lambda$, proves the limit.
\end{proof}

\subsection*{A finite version of the argument}
The formal proof makes the dependence on $\rho$ explicit and avoids passing to a countersequence. Choose positive integers $p,q,r,s$ with
\[
 \max\{3/2,\rho\}<r/s<p/q<\lambda .
\]
Fix $L\ge16$ large enough that
$20 q^{L-9}r^L\le p^{L-9}s^L$. Such an $L$ exists since $ps/(qr)>1$.
Put $F_0=80\cdot2^L$, $k=4F_0^2$, $R=4k^2+1$,
\[
 H=8k+2k^2(4k^2+2)+1,\qquad
 B=4F_0 H+1,\qquad I=160B.
\]
Take $w$ maximal such that some seed with the two-parity property through length $R$ has defect at least $w^2$. Thus $w\ge a$, and all eligible seeds have defect less than $(w+1)^2$. We may assume $a^2>256N$ since otherwise $n^2\le4096N$.

For a block $[j,j+L]$ with $I\le j$ and $j+L+R\le d$, put $m=b_j$ and $t=\lfloor m/40\rfloor$. The cut estimate gives $2(\ell_i+\ell_{i+1})\ge w$ up to the end of the block. Summing over disjoint pairs gives $m\ge40Bw$. The argument for~\eqref{slow}, with charge threshold $\lfloor\lfloor(w-1)/2\rfloor/2\rfloor$, gives $\ell_{j+4}\ge m-w$. If $b_{j+L}\le2^Lm$, the total ordered cost of the recursive cuts and small pieces is at most
\[
 b_{j+L}^2/k+u b_{j+L},\qquad
 u=\max\{4k(w+1),2k^2(4k^2+2)\}.
\]
Indeed, each larger unsplit piece meeting both end regions must be bipartite. In either extreme ball, if at most $2(w+1)$ vertices were on the clique side, more than $2(w+1)$ neighbors of the center would be on the independent side, each with more than $2(w+1)$ neighbors on that side inside the ball. This exceeds the defect budget. The two clique-side sets would in turn force too many missing pairs across the balls.

Since $b_{j+L}\le F_0t$, $u\le Hw$ and $4F_0u\le t$, the ordered cost plus $3N$ is less than $t^2$. The allowance $3N$ covers both orientations of skipped edges and exits from $B_{j+L-1}$ beyond the block. There must be at least $10t$ crossing vertices through $j+6$. Otherwise the union $S$ of pieces missing the last layer contains at least $10t$ vertices in each of $B_j$ and $L_{j+4}$. As fewer than $t^2$ edges leave $S$, it has a split of defect at most $2t^2$ by~\eqref{outside}. In either group at least $5t$ vertices have degree at least $5t$. If the corresponding region ($B_{j+1}$ or $B_{j+5}\setminus B_{j+2}$) contains at most $2t$ clique-side vertices, at least $3t$ of those high-degree vertices are on the independent side. Their ordered adjacencies on that side number at least $3t\cdot3t-t^2$, a contradiction. The two regions therefore yield more than $4t^2-N$ missing ordered pairs on the clique side, also impossible.

After shifting, apply~\eqref{cheap} twice as above. The two colors have at least $8t$ and $6t$ representatives respectively through index $j+9$. The selected vertex at each subsequent prefix loses less than $t$ edges and has retained degree at least $s_i-2t$. It must be on the last level. Thus $x_{i+1}\ge x_i+s_{i-2}-2t$. Use the weight of Section~8 with $p/q$ in place of $\lambda$ and $s_{i-2}-2t$ in place of $z$. Since $(p/q)(p/q-1)^2\le1$, each step multiplies this weight by at least $p/q$. The initial weight is at least $8t$ and the final weight at most $2b_{j+L}$. This gives $4t p^{L-9}\le q^{L-9}b_{j+L}$. Since $m\le80t$,
\[
 mp^{L-9}\le20q^{L-9} b_{j+L},\qquad
 mr^L\le s^L b_{j+L}.
\]
These inequalities also hold if $b_{j+L}>2^Lm$. Iteration over complete blocks gives
$n r^d\le4r^{I+R+L}Ns^d$, including the case of no complete block. Thus $c_\rho=1/(4096+4r^{I+R+L})$ suffices.

\section{Formal verification}

The companion archive at \href{https://doi.org/10.5281/zenodo.25795710}{doi:10.5281/zenodo.25795710} includes the proof sources, a build script and its verification log. It pins Lean 4.28.0 and Mathlib v4.28.0. The formalization uses \texttt{SimpleGraph} and defines a path recursively, removing its first vertex from the allowed set before continuing. Degrees always count neighbors in the entire host. The following declarations are in the namespace \texttt{Odd}.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Result & Lean declarations\\
\midrule
Theorem~\ref{main}, minimum orders & \texttt{allRate}, \texttt{finiteRate}\\
Construction for every odd length & \texttt{exactUpper}, \texttt{Lab.works}\\
Lemma~\ref{gap} and the lower bound & \texttt{split}, \texttt{balance}, \texttt{lower}, \texttt{need}\\
Proposition~\ref{fail}, regular inputs & \texttt{avoidFirst}, \texttt{regularFailure}\\
Theorem~\ref{finite}, bounded lengths & \texttt{grow}, \texttt{shortOdd}, \texttt{linear}\\
Theorem~\ref{cost}, growing range & \texttt{advance}, \texttt{layerCut}, \texttt{rangeCost}\\
Refined construction & \texttt{push}, \texttt{cheapStages}, \texttt{fastBound}\\
Layered lower bound & \texttt{forceLayer}, \texttt{frameRate}\\
Theorem~\ref{exp}, explicit recurrence & \texttt{highCheap}, \texttt{newLayer}, \texttt{slowBound}, \texttt{rateBound}\\
Sparse cuts and parity & \texttt{pieces}, \texttt{solidRobust}, \texttt{robustParity}\\
Crossing pieces & \texttt{crossingColor}, \texttt{intervalCut}\\
Separated sets and shifted levels & \texttt{separatedBands}, \texttt{windowGrowth}\\
Finite block and iteration & \texttt{blockStep}, \texttt{iterateRate}, \texttt{allHosts}\\
Real bounds and convergence & \texttt{sharpLower}, \texttt{sharpUpper}, \texttt{rootLimit}\\
Theorem~\ref{rate}, complete statement & \texttt{theoremSeven}\\
\bottomrule
\end{tabular}
\end{center}
For Proposition~\ref{fail}, \texttt{regularFailure} uses only the original edges, the required incidences with $T$, the complete join to $U$ and identical neighborhoods in $U$. It allows additional vertices and edges consistent with these hypotheses. The proof of \texttt{rangeCost} constructs the tripartite input, proves the short-path and layer inequalities and applies \texttt{layer\_growth}. For $d\ge5$, \texttt{slowBound} proves the integer recurrence bound in Theorem~\ref{exp}. More precisely, for $u_0=u_1=u_2=1$ and $u_{i+3}=u_{i+2}+u_i$, it gives $a^2\le16N$ or $a(u_{d-3}+1)\le N$ with $N=F_d^*(n)$. The declaration \texttt{rateBound} proves the corresponding uniform lower estimate for rational bases $p/q$ with $0<p\le2q$ and $p^3\le p^2q+q^3$. The passage to the real root $r$ and the uniform estimates as stated are proved on paper.

The declaration \texttt{theoremSeven} starts from the original minimum order \texttt{FS (budgetSet d) n}. The maximum in \texttt{bestSeed} is taken over integer square thresholds for the defect. The declarations \texttt{crossingMass} and \texttt{shiftedGrowth} account for the removed edges and establish the hypotheses of \texttt{windowGrowth}. The finite argument above yields \texttt{allHosts}, from which \texttt{chooseData} and \texttt{sharpLower} give the bound for each real $1<\rho<\lambda$. The upper bound at $\lambda$ follows by approximating from above in \texttt{fastBound} and bounding the change in a power.

For each $\varepsilon>0$, the formal statement supplies $D\ge1$ such that for every $d\ge D$ and every $n\ge3$ with $n\ge\lambda^d$, the ratio $F_d^*(n)/n$ has a nonnegative $d$th root and every such root lies within $\varepsilon$ of $\lambda$. The proof also establishes existence and uniqueness of the base above one. All axiom audits report only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

\par\vspace{1em}
\noindent{\footnotesize\textbf{Use of AI tools.} This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work and drafting text. The author directed the research, provided oversight of the work, made the decisions on its scope and presentation, reviewed the content and takes full responsibility for it.\par}

\end{document}